\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Yin Haining},pdftitle={Union-Closed Families Generated by Connected Sets in a Cactus}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newenvironment{proof}[1][Proof]{\par\smallskip\noindent\textit{#1.}\ }
  {\unskip\nobreak\hfill\(\square\)\par\smallskip}
\newcommand{\heading}[1]{\begin{center}{\LARGE\bfseries #1\par}
\vspace{0.8em}Yin Haining\\[2pt]
{\small Independent Researcher}\\
{\small Contact: \href{https://orcid.org/0009-0002-0767-5417}{ORCID 0009-0002-0767-5417}}\\[2pt]
3 January 2027\end{center}}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{mapsto}{21A6}
\fi

\begin{document}
\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\heading{Union-Closed Families Generated by\\Connected Sets in a Cactus}
\begin{abstract}
Let a nonempty collection of nonempty vertex sets, each inducing a
connected subgraph of a finite cactus, generate a family by unions.
Some vertex belongs to at least half of the distinct members. We find
a generator with at most two vertices meeting every generator that
intersects it, by choosing a deepest block and then a shortest trace
on a path. Two cycles joined at a vertex give a family whose generators
admit neither a tree representation nor a common circular order. Even
after exchanging the two classes of their incidence graph, the
neighborhoods have no tree representation. A
family of paths on a host of treewidth two shows where the two-vertex
argument fails.
\end{abstract}

\section{A local certificate}
Frankl's union-closed sets conjecture asks whether every finite family
closed under unions and containing a nonempty set has an element in at
least half its members. We consider families generated by sets connected
in a fixed graph. The graph has the ground elements as vertices. The
bipartite graph recording membership in generators is a different graph.

Let $\G$ be a finite nonempty collection of nonempty sets. Let $\F$
consist of all distinct unions of members of $\G$, with the empty union
optionally included. In particular we impose connectivity on the
generators alone. A \emph{cactus} is a finite simple graph in which each
edge belongs to at most one cycle. We allow disconnected hosts.

\begin{theorem}\label{th:cactus}
Suppose $G$ is a cactus and $G[S]$ is connected for every $S\in\G$.
There exist $E\in\G$ and $W\subseteq E$ with $1\le |W|\le2$ such that
\begin{equation}\label{eq:hit}
 S\in\G,\quad S\cap E\ne\varnothing
 \quad\Longrightarrow\quad S\cap W\ne\varnothing.
\end{equation}
In particular some $w\in W$ belongs to at least $|\F|/2$ members of $\F$.
\end{theorem}

The two-vertex criterion is the set-family form of the neighborhood
argument of Bruhn, Charbit, Schaudt and Telle \cite[Lemma 10]{bcst}.
They apply it to bipartitioned circular interval graphs
\cite[Theorem 11]{bcst}. Liu and Xu \cite[Theorems 1--3]{lx}
study union-closed families whose members are tree convex, and state
a result for tree-convex bipartite graphs in their Theorem 4.
Our concern is the existence of the certificate when generators can
pass through several cycles and cut vertices. We include the counting
argument to specify precisely which intersections must be tested.

We recall the instance-level counting relation of
\cite[Proposition 2.1]{nived} for the incidence graph
with vertex classes $X$ (ground elements) and $Y$ (generators).
Count all distinct unions, including the empty union. For a union $U$
put $D(U)=\{y\in Y:N(y)\subseteq U\}$. Its neighborhoods have union
$N(D(U))=U$. Then $(X\setminus U)\cup D(U)$ is a maximal independent
set: an omitted ground element touches $D(U)$, and an omitted
generator touches $X\setminus U$. Conversely, if a maximal
independent set has generator part $D$, its ground part must be
$X\setminus N(D)$ and maximality forces $D=D(N(D))$. This gives a
bijection, so the fraction of maximal independent sets containing a
ground element is one minus its union frequency. Deleting the empty
union only reduces the denominator in the half-frequency conclusion.
The graph decomposition criteria of Nived \cite[Section 3]{nived}
concern the incidence graph. Our block argument uses the vertex host.

\begin{lemma}\label{lem:count}
If a nonempty $E\in\F$ and $W\subseteq E$, $1\le |W|\le2$, satisfy
\eqref{eq:hit}, then some element of $W$ has frequency at least $|\F|/2$.
\end{lemma}
\begin{proof}
A union avoiding $W$ is disjoint from $E$, since otherwise one of its
generators would violate \eqref{eq:hit}. Therefore $U\mapsto U\cup E$
injects the members avoiding $W$ into the members containing all of $W$.
Deleting $E$ recovers the input. For one vertex this proves the claim.
For two vertices let $n_j$ count members containing exactly $j$ vertices
of $W$. Their two frequencies sum to $n_1+2n_2\ge n_0+n_1+n_2$,
since $n_2\ge n_0$.
\end{proof}

\section{Selecting a generator in the block tree}
Work in any component containing a generator. Form the incidence tree $T$
with a node for every original vertex and a node for each block, joining
a vertex to all its incident blocks. Blocks are bridges or cycles.
This is the usual block-cut tree with noncut vertices included as leaves,
or a single node for an isolated vertex. Root $T$ at an original vertex.
Let $T_S$ be the minimal subtree spanning the vertex nodes of $S$, and
let $h(S)$ be its unique node closest to the root.

\begin{lemma}
The original vertex nodes of $T_S$ are exactly $S$. For each block $B$,
the trace $S\cap V(B)$, when nonempty, is connected in $B$.
\end{lemma}
\begin{proof}
Take a spanning tree of $G[S]$ and replace each of its edges $uv$ by
the walk $u,B,v$ in $T$ through the block containing that edge. The union
is connected, contains $T_S$, and introduces no new vertex nodes.
For the second claim, a simple path between distinct vertices of $B$
cannot leave $B$ and reenter it. Returning at the same vertex repeats a
vertex, while returning at a different vertex would join two neighbors
of the block node in $T-B$. Thus paths in $G[S]$ between vertices of
the trace stay in the block.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cactus}]
Choose a node $h=h(E)$ of maximum depth among all generators in the
component, leaving the choice of $E$ with this top node open for the
moment. Whenever $S$ meets $E$ at $x$, both $h(S)$ and $h$ lie on the
root-to-$x$ path. By maximality $h(S)$ is an ancestor of $h$ or equals
it. Consequently $T_S$ contains the path from $h$ to $x$.

If $h$ is a vertex node, the lemma gives $h\in S\cap E$ for every such
$S$. Take $W=\{h\}$. Otherwise $h$ is a block node $B$. Its parent
vertex $p$ is absent from $E$. Minimality of $T_E$ implies that $B$ has
at least two children in $T_E$, for no block node can be a leaf of a
minimal subtree spanning vertex nodes. Thus $B$ is a cycle.

Among generators with top $B$, take $E$ minimizing the number of vertices
of its trace $I=E\cap V(B)$. The trace is an interval in the path $B-p$.
Let $W$ be its endpoints. Given $x\in S\cap E$, the first vertex on the
path from $B$ to $x$ in $T$ belongs to both traces. This includes the
case when $x$ lies outside $B$. If $h(S)=B$, its trace is an interval
of $B-p$ at least as long as $I$. An interval meeting $I$ and missing
both endpoints would lie strictly inside it. If $h(S)$ is higher, its
trace contains $p$ and is connected in the cycle. A path in this trace
from $p$ to $I$ first enters at an endpoint. Thus \eqref{eq:hit} holds
in both cases. Generators in other components miss $E$.
Lemma~\ref{lem:count} finishes the proof.
\end{proof}

\section{Two boundaries of the argument}
\paragraph{Two cycles cannot always be replaced by one.}
Take two 18-cycles sharing exactly one vertex. On each take all 18
windows of seven consecutive vertices. These 36 generators have equal
size and are distinct. Every generating collection for the same union
family must contain them, since they are its minimal nonempty members.

Suppose they were connected in a tree on the ground set. Fix one cycle's
18 vertices. Its windows require $18\cdot6=108$ incidences of tree edges
with windows. Every pair of distinct cycle vertices belongs to at most
six windows, since at most six starting positions can include both.
The forest induced on these 18 vertices has at most 17 edges, allowing
at most $17\cdot6=102$ incidences. This is impossible. A common cyclic
order in which every generator is consecutive also fails. Cut the order
at a vertex belonging only to the other cycle. All windows of the first
cycle become linear intervals and would be connected on a path, giving
the same contradiction. These obstructions concern representations of
the generators on the given ground set.

Exchanging the incidence classes still gives no tree representation.
On one fixed cycle label the 18 windows by their starts. Each of the
17 unshared ground vertices belongs to seven windows on this cycle
only. In a tree on all 36 windows, connectedness of these 17
neighborhoods requires $17\cdot6=102$ edge incidences, all within
the 18 window nodes of the chosen cycle. A pair of starts has at
most six common ground vertices, with six possible only for adjacent
starts. Of the 18 adjacent pairs, six have the shared vertex among
their six common vertices: these are the consecutive pairs within
the seven windows containing that vertex. After omitting that vertex,
at most twelve pairs can contribute six incidences, all others at
most five. The induced forest has at most 17 edges and hence can
supply at most $12\cdot6+5\cdot5=97$ incidences. This rules out tree
convexity of the generator incidence graph in either orientation.

The same obstructions have three-set witnesses. Number the cycle modulo
18 with the shared point at zero. The windows starting at $0,6,12$
meet pairwise with empty triple intersection. So do the window
neighborhoods of $1,7,13$. Neither triple can be a family of subtrees
of a tree, by the Helly property.

\paragraph{A host of treewidth two without the certificate.}
Let the nine points be the edges of $K_{3,3}$, written as the cells
$(i,j)$ of a $3$ by $3$ array. The six generators are the three rows and
three columns. Make each diagonal cell $(i,i)$ a hub and join each
off-diagonal cell $(i,j)$ to $(i,i)$ and $(j,j)$. Each generator induces
a path of length two. A tree decomposition has the three hubs in a
central bag and one leaf bag per off-diagonal cell with its two neighbors.
This gives width two, and a cycle precludes width one.

\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(92,38)
\put(46,34){\circle*{2}}\put(14,2){\circle*{2}}\put(78,2){\circle*{2}}
\put(46,34){\line(-2,-1){24}}\put(22,22){\line(-2,-5){8}}
\put(46,34){\line(-5,-4){20}}\put(26,18){\line(-3,-4){12}}
\put(46,34){\line(2,-1){24}}\put(70,22){\line(2,-5){8}}
\put(46,34){\line(5,-4){20}}\put(66,18){\line(3,-4){12}}
\put(14,2){\line(1,0){64}}
\put(14,2){\line(4,1){32}}\put(46,10){\line(4,-1){32}}
\multiput(22,22)(48,0){2}{\circle*{1.5}}
\multiput(26,18)(40,0){2}{\circle*{1.5}}
\multiput(46,2)(0,8){2}{\circle*{1.5}}
\small
\put(46,37){\makebox(0,0){$11$}}\put(10,2){\makebox(0,0){$22$}}
\put(82,2){\makebox(0,0){$33$}}
\put(19,24){\makebox(0,0){$12$}}\put(73,24){\makebox(0,0){$13$}}
\put(30,18){\makebox(0,0){$21$}}\put(62,18){\makebox(0,0){$31$}}
\put(46,13){\makebox(0,0){$23$}}\put(46,5){\makebox(0,0){$32$}}
\end{picture}

{\small The nine-point host. Labels $ij$ denote cells $(i,j)$.
Each row and column runs through its diagonal hub.}
\end{center}

Let $E$ be any nonempty union of generators. If $E$ is a single row or
column, it meets four generators, but two of its points meet at most
three. If $E$ uses at least two distinct generators, it meets at least
five. Indeed two parallel lines meet themselves and all three lines in
the other direction, while a row and a column together meet all six.
Two points meet at most four generators. Hence even allowing $E$ to be
any nonempty member cannot produce \eqref{eq:hit}.

The half-frequency conclusion nevertheless holds. With the empty union
included, complements of members are precisely the empty set and the
nonempty rectangles $I\times J$ for nonempty subsets of rows and columns.
There are $1+7^2=50$ members. A given cell belongs to $4^2=16$ rectangles,
so its frequency in the union family is $34$. The example limits the
certificate and leaves open how to prove the frequency conclusion on
more general hosts.

\section*{Reproducibility}
The numerical archive accompanying this paper contains
\texttt{checks/verify.py}. From the extracted archive, run
\texttt{python -I -B check\_all.py} to reproduce the two-cycle
incidence counts and the nine-point example.

\section*{Acknowledgment and license}
This work was carried out using OpenAI Codex on Pangpang Research, an AI4Science platform developed by the author. Codex helped draft and organize the proof, write the example checker, and verify the window incidences and union counts.

\noindent This manuscript is licensed under the \href{https://creativecommons.org/licenses/by-sa/4.0/}{Creative Commons Attribution-ShareAlike 4.0 International License (CC BY-SA 4.0)}.

\end{document}